\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Uncountable chains of pointed connected spaces need not have weak colimits that preserve homotopy groups, as conjectured by Arlin and Christensen},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\cC}{\mathcal C}
\newcommand{\cG}{\mathcal G}
\newcommand{\cN}{\mathcal N}
\newcommand{\Hot}{\mathrm{Hot}}
\newcommand{\Hotc}{\mathrm{Hot}_{*,c}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\PExt}{\operatorname{PExt}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\bA}{\mathbb A}

\title{Uncountable chains of pointed connected spaces\\ need not have weak colimits that preserve homotopy groups,\\ as conjectured by Arlin and Christensen}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Arlin and Christensen conjectured that the set of spheres is not bounded, in the sense of Heller, in the homotopy category of pointed connected
spaces. We prove this. For every ordinal \(\kappa\) of uncountable cofinality and all \(p,q\ge1\) the chain of the spaces
\(X_\alpha=\bigl(\bigvee_{\beta<\alpha}S^p\bigr)\times S^q\), \(\alpha<\kappa\), has no weak colimit \(W\) for which
\(\varinjlim\pi_n(X_\alpha)\to\pi_n(W)\) is bijective for all~\(n\). The proof comes down to the fact that in a finite graph with even degrees every
cut has an even number of edges. No other set of spaces that jointly reflects isomorphisms is bounded either, so Heller's representability
theorem, as stated, does not imply Brown's theorem. A variant of the proof shows that compatible homotopy classes of maps on the finite subcomplexes of an
uncountable complex need not come from a map on the whole complex. From a theorem of Bazzoni and \v{S}\v{t}ov\'{\i}\v{c}ek on abelian groups we deduce that
chains of Eilenberg--Mac~Lane spectra need not have minimal weak colimits. Finally we ask how large the homotopy groups of a space \(Y\) have to
be if maps to \(Y\) are to show that the homotopy colimit of some chain of length \(\kappa\) is not a weak colimit. Groups of cardinality at
most \(\mu\) suffice if and only if there is no \(\mu^+\)-complete ultrafilter on \(\kappa\) that contains all final segments.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The conjecture}

A \emph{weak colimit} of a diagram in a category is a cocone through which every cocone factors, not necessarily in a unique way. In homotopy
categories weak colimits exist, but they are far from unique: if \(W\) is a weak colimit of a diagram of pointed connected spaces, so is
\(W\vee Z\) for every~\(Z\). For a sequence \(X_0\to X_1\to\cdots\) there is a good one, Milnor's mapping telescope
\cite[p.~338]{Milnor1962}. Its homotopy groups are the direct limits of the groups \(\pi_n(X_i)\). We ask whether longer chains of spaces have weak colimits with this property.

The question comes from Heller's abstract version \cite{Heller1981} of Brown's representability theorem. We use the terms of Arlin and
Christensen \cite[Definition~1.1]{ArlinChristensen2023}. Let \(\cG\) be a set of objects of a category~\(\cC\). It \emph{jointly reflects
isomorphisms} if a morphism \(f\) of \(\cC\) is an isomorphism as soon as \(\cC(S,f)\) is bijective for all \(S\in\cG\). A cocone \(W\) of a
diagram \(D\) is \emph{\(\cG\)-privileged} if \(\varinjlim_i\cC(S,D_i)\to\cC(S,W)\) is bijective for all \(S\in\cG\). For an ordinal \(\kappa\)
the set \(\cG\) is \emph{\(\kappa\)-bounded} if every diagram \(\kappa\to\cC\) has a \(\cG\)-privileged weak colimit, and it is \emph{bounded} if it
is \(\kappa\)-bounded for all sufficiently large regular cardinals~\(\kappa\). Heller's theorem says: if \(\cC\) has coproducts and weak pushouts
and contains a bounded set that jointly reflects isomorphisms, then the representable functors \(\cC^{\mathrm{op}}\to\mathrm{Set}\) are those that
take coproducts to products and weak pushouts to weak pullbacks; see \cite[pp.~2975--2976]{ArlinChristensen2023}.

Let \(\Hotc\) be the homotopy category of pointed connected spaces. By Whitehead's theorem the set of the spheres \(S^n\), \(n\ge1\), jointly
reflects isomorphisms in \(\Hotc\), and a cocone \(W\) is privileged for it if and only if \(\varinjlim\pi_n(D_\alpha)\to\pi_n(W)\) is bijective for
all~\(n\). The telescope shows that the set of spheres is \(\kappa\)-bounded if \(\kappa\) is a limit ordinal of countable cofinality. In the
homotopy category \(\Hot\) of spaces without base point the set of spheres is not \(\kappa\)-bounded for any ordinal \(\kappa\) of uncountable
cofinality. This is a theorem of Arlin and Christensen \cite[Theorem~3.1]{ArlinChristensen2023}, and they conjecture that the set of spheres is
not bounded in \(\Hotc\) either \cite[pp.~2977--2978]{ArlinChristensen2023}. We prove this conjecture.

\begin{maintheorem}\label{thm:A}
Let \(\kappa\) be an ordinal of uncountable cofinality, let \(p,q\ge1\), and let \(X_\alpha=\bigl(\bigvee_{\beta<\alpha}S^p\bigr)\times S^q\) for
\(\alpha\le\kappa\). The chain \((X_\alpha)_{\alpha<\kappa}\) of inclusions has no weak colimit \(W\) in \(\Hotc\) for which
\(\varinjlim_{\alpha<\kappa}\pi_n(X_\alpha)\to\pi_n(W)\) is bijective for all \(n\ge1\). Hence, for a limit ordinal \(\kappa\), the set of spheres is
\(\kappa\)-bounded in \(\Hotc\) if and only if \(\kappa\) has countable cofinality. In particular, it is not bounded.
\end{maintheorem}

\begin{maintheorem}\label{thm:B}
No set of objects of \(\Hotc\) that jointly reflects isomorphisms is bounded.
\end{maintheorem}

So Heller's theorem, as stated, cannot be applied to \(\Hotc\), whatever set of spaces one chooses, and it does not imply Brown's theorem. Its
proof, however, only needs a set that jointly reflects isomorphisms and is \(\kappa\)-bounded for one regular cardinal~\(\kappa\). As Arlin and
Christensen point out, the spheres satisfy this with \(\kappa=\aleph_0\) \cite[p.~2978]{ArlinChristensen2023}. For \(\kappa=\aleph_0\) Heller's
theorem has been extended to higher categories by Nguyen, Raptis and Schrade \cite[Theorem~4.2.11]{NguyenRaptisSchrade2022}.

The proof of Theorem~\ref{thm:A} can be adapted to directed sets in place of chains. In Section~\ref{sec:directed} we obtain in this way a complex \(X\) and a
space \(Y'\) for which the map \([X,Y']\to\varprojlim[K,Y']\), where \(K\) runs through the finite subcomplexes of~\(X\), is not surjective. Whether such an
example exists had been left open by Warner \cite[p.~5-93]{Warner2022}.

\subsection{The idea of the proof}

By Whitehead's theorem a weak colimit as in Theorem~\ref{thm:A} would be isomorphic to \(X_\kappa\). So we need a space \(Y\), a \emph{test space},
and compatible homotopy classes \(f_\alpha\colon X_\alpha\to Y\) that do not come from a map \(X_\kappa\to Y\). Arlin and Christensen report that
Franke, in the introduction to \cite{Franke2001}, suggests comparing weak colimits with homotopy colimits by means of the Bousfield--Kan spectral
sequence, and that they could not find an example in which they could prove that a certain differential is not zero
\cite[p.~2977]{ArlinChristensen2023}. In the following example the differential \(d_2\) is not zero. Behind it is a theorem of Mitchell
\cite[Corollary~36.9]{Mitchell1972}, \cite[Theorem~A]{Mitchell1973}: if \(\kappa\) has uncountable cofinality, then \(\varprojlim^2\) is not zero on the inverse systems of length~\(\kappa\). The
graphs that we use form the canonical example of this (Remark~\ref{rem:BK}).

Our \(Y\) is the homotopy fibre of a cup product
\[
  K(V,p)\times K(L,q+1)\longrightarrow K(N,p+q+1).
\]
Here \(L\) is the group of the finite graphs with the vertex set \(\kappa\) in which all degrees are even, \(N\) is the group of the finite subsets
of \(\kappa\), both with the symmetric difference as addition, and \(V\) is the vector space over \(\FF_2\) with a basis \((t_\beta)_{\beta<\kappa}\).
The pairing \(V\times L\to N\) sends \((t_\beta,y)\) to the set of the neighbours of \(\beta\) in the graph~\(y\). Consider the maps
\(X_\alpha\to Y\) that send the \(\beta\)-th sphere \(S^p\) to \(t_\beta\) and have the component \(0\) in \(K(L,q+1)\). Such a map is given by a finite
subset \(c_\beta\) of \(\kappa\) for every \(\beta<\alpha\), one for each cell of dimension \(p+q\). Two of these families \((c_\beta)\) give the same
homotopy class if and only if their difference consists of the sets of neighbours of the vertices \(\beta<\alpha\) in a graph \(y\in L\). Let
\(f_\alpha\) be given by \(c_0=\{\alpha\}\) and \(c_\beta=\emptyset\) for \(0<\beta<\alpha\). For \(\alpha<\alpha'\) the triangle with the
vertices \(0,\alpha,\alpha'\) shows that \(f_{\alpha'}\) extends~\(f_\alpha\). If all \(f_\alpha\) came from one map \(X_\kappa\to Y\), then there would
be, for a large \(\alpha\), a graph in \(L\) with exactly one edge between \([0,\alpha)\) and \([\alpha,\kappa)\). This is impossible, because every
cut of a finite graph with even degrees has an even number of edges.

\subsection{Spaces without base point, groups and spectra}

The same graphs give a short proof of the theorem of Arlin and Christensen for \(\Hot\), also for their own chain, which consists of wedges of
circles (Section~\ref{sec:free}).

For regular cardinals \(\kappa\) the conjecture also follows from a theorem on abelian \(p\)-groups which Bazzoni and \v{S}\v{t}ov\'{\i}\v{c}ek
published in 2013 \cite[Theorem~2.5]{BazzoniStovicek2013}, before the conjecture was made. We have not found this observation in the literature.
They consider a chain of groups \(P_\beta\), \(\beta<\kappa\), with fewer than \(\kappa\) elements, and show that its union \(P_\kappa\) has
\(\kappa\)-pure projective dimension at least~\(2\). We show in Section~\ref{sec:groups} that this means that
\(\Ext(P_\kappa,G)\to\varprojlim\Ext(P_\beta,G)\) is not surjective for a suitable group~\(G\). So the spaces \(K(P_\beta,2)\) form a chain as in the
conjecture, and one obtains the corresponding result for spectra.

\begin{maintheorem}[after Bazzoni and \v{S}\v{t}ov\'{\i}\v{c}ek]\label{thm:C}
Let \(\kappa\) be an uncountable regular cardinal. There is a chain of abelian groups \((P_\beta)_{\beta<\kappa}\) with \(|P_\beta|<\kappa\) such that
the chain of the Eilenberg--Mac~Lane spectra \(HP_\beta\) has no weak colimit \(W\) in the stable homotopy category for which
\(\varinjlim\pi_n(HP_\beta)\to\pi_n(W)\) is bijective for all \(n\in\ZZ\).
\end{maintheorem}

So the stable homotopy category does not have all minimal weak colimits in the sense of Margolis \cite[Chapter~3]{Margolis1983} and of Hovey,
Palmieri and Strickland \cite[Definition~2.2.1]{HoveyPalmieriStrickland1997}. The existence of minimal weak colimits of filtered diagrams of spectra is called an open
problem in \cite[p.~453]{Rosicky2005}. Christensen doubted that for a filtered diagram of abelian groups \(G_\alpha\) with the direct limit \(G\) the
spectrum \(HG\) is always a minimal weak colimit of the spectra \(HG_\alpha\) \cite[Section~6.1]{Christensen1998}. The chain \((P_\beta)\) shows that his
doubt was justified.

There is a consequence for Rosick\'y's functors. Let \(\lambda\) be a regular cardinal, and assign to a space \(X\) the functor
\(E_\lambda(X)=[-,X]\) on the homotopy category of the spaces with fewer than \(\lambda\) cells. Is \(E_\lambda\) full? Rosick\'y stated that it is, for
spaces and for spectra, if \(\lambda=\aleph_1\) and for many other uncountable cardinals~\(\lambda\) \cite[5.10 and~5.11]{Rosicky2005}. A note
at the end of the erratum withdraws the proof and leaves the statements open \cite[p.~24]{Rosicky2008}. From \cite[Proposition~1.6]{Rosicky2008} he
concludes that for spaces without base point and all sufficiently large \(\lambda\) the functor \(E_\lambda\) is not both full and surjective on
isomorphism classes of objects, since idempotents need not split there. For the derived category of \(\ZZ\) the answer is negative for every uncountable
regular~\(\lambda\). This follows from the theorems of Braun and G\"obel \cite{BraunGobel2012} and of Bazzoni and
\v{S}\v{t}ov\'{\i}\v{c}ek on \(\lambda\)-pure projective dimensions; see \cite[Section~5]{BazzoniStovicek2013}, the introduction of
\cite{MuroRaventos2016}, and \cite[Section~5]{CasacubertaRosicky2020}. Theorems \ref{thm:A} and~\ref{thm:C} give the same answer for spaces and for
spectra: \(E_\lambda\) is not full for any uncountable regular~\(\lambda\) (Corollaries \ref{cor:rosicky} and~\ref{cor:rosicky-spectra}). For
\(\lambda=\aleph_0\) it is full for spectra by a theorem of Adams \cite[p.~452]{Rosicky2005}, but not for spaces (Corollary~\ref{cor:finite}).

\subsection{The size of the test spaces}

The homotopy groups of the space \(Y\) above have the cardinality of~\(\kappa\). How large must they be? Unlike Theorem~\ref{thm:A}, the answer
depends on large cardinals. In the following theorem a chain of
spaces is a functor from the ordered set \(\kappa\) to simplicial sets, and \(X_\kappa\) denotes its direct limit, which is also its homotopy
colimit. For infinite \(\mu\), an ultrafilter is \emph{\(\mu^+\)-complete} if it is closed under intersections of at most \(\mu\) sets.

\begin{maintheorem}\label{thm:D}
For every infinite cardinal \(\mu\) there is an abelian group \(A_\mu\) with \(|A_\mu|=\mu\), where one can take \(A_{\aleph_0}=\ZZ\), such that for
every ordinal \(\kappa\) of uncountable cofinality the following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{D:a} There is a \(\mu^+\)-complete ultrafilter on \(\kappa\) that contains the sets \([\alpha,\kappa)\) for all \(\alpha<\kappa\).
\item\label{D:b} For every chain \((X_\alpha)_{\alpha<\kappa}\) of pointed connected spaces and every pointed connected space \(Y\) with
\(|\pi_n(Y)|\le\mu\) for all \(n\) the map \([X_\kappa,Y]\to\varprojlim[X_\alpha,Y]\) is surjective.
\item\label{D:c} For every chain \((X_\alpha)_{\alpha<\kappa}\) of simply connected spaces the map
\(H^3(X_\kappa;A_\mu)\to\varprojlim H^3(X_\alpha;A_\mu)\) is surjective.
\end{enumerate}
The equivalence also holds for chains of spectra, with spectra \(Y\) in \textup{\ref{D:b}} and with \(H^1\) in place of \(H^3\)
in~\textup{\ref{D:c}}.
\end{maintheorem}

If the homotopy groups of \(Y\) are finite, then the map in \ref{D:b} is bijective for every chain. This follows from a theorem of Sullivan
\cite[Proposition~3.1]{Sullivan2005}, and it is the reason why Theorem~\ref{thm:D} begins with infinite cardinals. If \(\mu=|\kappa|\), there is
no ultrafilter as in~\ref{D:a}. So there is a chain of simply connected spaces of length \(\kappa\) whose homotopy colimit is
not a weak colimit, and the single space \(K(A_\mu,3)\) is enough to see this. This proves the conjecture once more. If \(\kappa\) is smaller than the
first measurable cardinal, then already integral cohomology \(H^3(-;\ZZ)\) is enough. If \(\kappa\) is a measurable cardinal, then a space \(Y\)
which shows that some \(X_\kappa\) is not a weak colimit must have a homotopy group with at least \(\kappa\) elements, as in our example. By a
theorem of Usuba, an uncountable cardinal \(\lambda\) is \(\omega_1\)-strongly compact if and only if
\(H^3(X_\kappa;\ZZ)\to\varprojlim H^3(X_\alpha;\ZZ)\) is surjective for all regular \(\kappa\ge\lambda\) and all chains of simply connected spaces of
length~\(\kappa\) (Corollary~\ref{cor:cardinals}). Eda and Abe have characterized these cardinals by homomorphisms of abelian groups
\cite{EdaAbe1987}.

\medskip
We came to the question through Grothendieck's notes on closed model categories, where he asks whether filtering direct limits exist in the
homotopy category \cite[scan~19]{Grothendieck107}. This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. No human has
checked it.

\subsection*{Conventions}

Spaces are CW complexes or simplicial sets; \([X,Y]\) denotes the set of pointed homotopy classes, except in Section~\ref{sec:free}. An ordinal is
the set of the smaller ordinals. A \emph{chain} of length \(\kappa\) is a functor on the ordered set~\(\kappa\). We write \(\varprojlim^i\) for the
derived functors of the inverse limit of inverse systems of abelian groups \((M_\alpha)_{\alpha<\kappa}\). They are the cohomology groups of the
complex with the terms \(\prod_{\beta_0<\cdots<\beta_i}M_{\beta_0}\), and for a constant system they vanish if \(i>0\), because \(\kappa\) has a
smallest element.

\section{Even graphs and the proof of Theorems \ref{thm:A} and~\ref{thm:B}}\label{sec:graphs}

\subsection{A lemma on graphs}

Let \(\kappa\) be an ordinal. A \emph{finite graph} on \(\kappa\) is a finite set \(y\) of two-element subsets of \(\kappa\), the edges of~\(y\).
For \(\beta<\kappa\) let \(y(\beta)\) be the set of the neighbours of~\(\beta\), that is, of all \(\gamma\) with \(\{\beta,\gamma\}\in y\). The graph is
\emph{even} if \(|y(\beta)|\) is even for all~\(\beta\). Let \(N\) be the group of the finite subsets of \(\kappa\), with the symmetric difference as
addition. The even finite graphs on \(\kappa\) form a group \(L\), again with the symmetric difference, and \(y\mapsto y(\beta)\) is a homomorphism
\(L\to N\) for every~\(\beta\). Both groups are vector spaces over~\(\FF_2\).

\begin{lemma}\label{lem:parity}
Let \(\kappa\) be an ordinal of uncountable cofinality. There are no families \((c_\beta)_{\beta<\kappa}\) in \(N\) and
\((y_\alpha)_{1\le\alpha<\kappa}\) in \(L\) such that
\begin{equation}\label{eq:data}
  y_\alpha(0)=c_0+\{\alpha\}\qquad\text{and}\qquad y_\alpha(\beta)=c_\beta\quad\text{for }0<\beta<\alpha.
\end{equation}
\end{lemma}

\begin{proof}
Suppose that there are such families. Let \(B\) be the set of all \(\beta>0\) with \(c_\beta\ne\emptyset\). For every \(\alpha\) the elements
\(\beta<\alpha\) of \(B\) are vertices of the finite graph \(y_\alpha\) which lie on an edge, so there are only finitely many of them. Since \(\kappa\)
has uncountable cofinality, every countable subset of \(B\) is contained in some \(\alpha<\kappa\). Hence \(B\) is finite.

So there is an \(\alpha<\kappa\) that is larger than \(0\), than all elements of \(B\) and than all elements of the finitely many finite sets
\(c_0\) and \(c_\beta\), \(\beta\in B\). By \eqref{eq:data} exactly one edge of \(y_\alpha\) joins an element of \([0,\alpha)\) to an element of
\([\alpha,\kappa)\), namely \(\{0,\alpha\}\). But the sum of the degrees \(|y_\alpha(\beta)|\) over all \(\beta<\alpha\) is even, and it has the
same parity as the number of the edges between \([0,\alpha)\) and \([\alpha,\kappa)\), because the edges inside \([0,\alpha)\) are counted twice.
\end{proof}

\subsection{The test space}\label{ssec:test}

Let \(V\) be the vector space over \(\FF_2\) with the basis \((t_\beta)_{\beta<\kappa}\), and let \(V\times L\to N\), \((v,y)\mapsto v\cdot y\), be the
bilinear map with \(t_\beta\cdot y=y(\beta)\). Together with the cup product it gives products
\(H^i(X;V)\times H^j(X;L)\to H^{i+j}(X;N)\) for every space~\(X\). Let \(p\ge1\) and \(q\ge0\), and let \(E=K(V,p)\times K(L,q+1)\). The product of
the two fundamental classes is an element of \(H^{p+q+1}(E;N)\). It vanishes on the wedge \(K(V,p)\vee K(L,q+1)\). So it can be represented by a map
\[
  k\colon K(V,p)\times K(L,q+1)\longrightarrow K(N,p+q+1)
\]
that sends the wedge to the base point. Let \(Y=Y_{p,q}\) be the homotopy fibre of~\(k\). Since \(k\) induces the zero map on homotopy groups,
\(Y\) is connected, and its homotopy groups come from \(V\) in degree \(p\), from \(L\) in degree \(q+1\) and from \(N\) in degree~\(p+q\); the
others are~\(0\).

\begin{lemma}\label{lem:classes}
Let \(X\) be a pointed connected space, \(u\in H^p(X;V)\) and \(q\ge1\). The pointed homotopy classes of maps \(X\to Y\) with the image \((u,0)\) in
\([X,E]=H^p(X;V)\times H^{q+1}(X;L)\) correspond, naturally in \(X\), to the elements of the group
\begin{equation}\label{eq:classes}
  H^{p+q}(X;N)\big/\bigl(u\cup H^q(X;L)\bigr).
\end{equation}
For homotopy classes of maps without base points the same is true for all \(q\ge0\).
\end{lemma}

\begin{proof}
Let \(e\colon X\to E\) be a map with the first component \(u\) and with a constant second component. Then \(k\circ e\) is constant. The space
\(\Map_*(X,Y)\) of pointed maps is the homotopy fibre of the map \(\Map_*(X,E)\to\Map_*(X,K(N,p+q+1))\) given by~\(k\). Therefore the classes in
question are the orbits of the group \(\pi_1(\Map_*(X,E),e)\) in the group
\[
  \pi_1\bigl(\Map_*(X,K(N,p+q+1)),*\bigr)=H^{p+q}(X;N),
\]
on which it operates by translations through the homomorphism given by~\(k\). A loop in \(\Map_*(X,E)\) with the origin \(e\) is a map
\(S^1\times X\to E\) with the two components \(1\times u+s\times a\) and \(s\times b\). Here \(s\) is the generator of \(H^1(S^1;\ZZ)\), and
\(a\in H^{p-1}(X;V)\) and \(b\in H^q(X;L)\) are arbitrary, where the cohomology is reduced. As \(s^2=0\), the product of the two components is
\(s\times(u\cup b)\). So the loop operates by the translation with \(u\cup b\). For maps without base points the argument is the same with unreduced
cohomology. The reduced and the unreduced group \(H^q(X;L)\) differ only for \(q=0\). The naturality is clear from the construction.
\end{proof}

\subsection{Proof of Theorem \ref{thm:A}}\label{ssec:proofA}

Let \(\kappa\) be an ordinal of uncountable cofinality, let \(p,q\ge1\) and \(Y=Y_{p,q}\). For \(\alpha\le\kappa\) the space
\(X_\alpha=\bigl(\bigvee_{\beta<\alpha}S^p\bigr)\times S^q\) has, besides the base point and the cell \(S^q\), a cell of dimension \(p\) and a cell
of dimension \(p+q\) for every \(\beta<\alpha\). The boundary maps between the cellular chains are zero. So \(H_n(X_\alpha)\) is free,
\(H^n(X_\alpha;A)=\Hom(H_n(X_\alpha),A)\) for every abelian group \(A\), and
\begin{equation}\label{eq:Hlim}
  H^n(X_\kappa;A)=\varprojlim_{\alpha<\kappa}H^n(X_\alpha;A).
\end{equation}
In particular \(H^{p+q}(X_\alpha;N)=\prod_{\beta<\alpha}N\).

\begin{proposition}\label{prop:notonto}
The map \([X_\kappa,Y]\to\varprojlim_{\alpha<\kappa}[X_\alpha,Y]\) is not surjective.
\end{proposition}

\begin{proof}
Let \(u\in H^p(X_\kappa;V)\) be the inverse image of the class on \(\bigvee_{\beta<\kappa}S^p\) with the value \(t_\beta\) on the \(\beta\)-th sphere,
and let \(u_\alpha\) be its restriction to~\(X_\alpha\). We determine the group \eqref{eq:classes} for \(X_\alpha\) and~\(u_\alpha\). An element of
\(H^q(X_\alpha;L)\) is the sum of the inverse image of an element \(y\in H^q(S^q;L)=L\) and, if \(p=q\), of the inverse image of a class on
\(\bigvee_{\beta<\alpha}S^p\). The product of \(u_\alpha\) with the latter is~\(0\), because products of classes of positive degree vanish on a wedge
of spheres. The product of \(u_\alpha\) with the former is the family \((t_\beta\cdot y)_{\beta<\alpha}\). So by Lemma~\ref{lem:classes} the
classes in \([X_\alpha,Y]\) over \((u_\alpha,0)\) correspond to the elements of
\begin{equation}\label{eq:quotient}
  \Bigl(\prod_{\beta<\alpha}N\Bigr)\Big/\bigl\{(y(\beta))_{\beta<\alpha}\,\bigm|\,y\in L\bigr\},
\end{equation}
and the restriction to smaller \(\alpha\) is the projection of the product.

For \(1\le\alpha<\kappa\) let \(f_\alpha\in[X_\alpha,Y]\) be the class over \((u_\alpha,0)\) that is given by the family
\(c^\alpha\) with \(c^\alpha_0=\{\alpha\}\) and \(c^\alpha_\beta=\emptyset\) for \(0<\beta<\alpha\). Let \(\alpha<\alpha'\). On \([0,\alpha)\) the
families \(c^\alpha\) and \(c^{\alpha'}\) differ only at \(\beta=0\), by the set \(\{\alpha,\alpha'\}\). This difference is the family
\((y(\beta))_{\beta<\alpha}\) for the triangle \(y\) with the vertices \(0,\alpha,\alpha'\). So the restriction of \(f_{\alpha'}\) to \(X_\alpha\)
is~\(f_\alpha\), and the \(f_\alpha\) define an element of \(\varprojlim[X_\alpha,Y]\).

Suppose that there is a class \(f\in[X_\kappa,Y]\) with the restrictions~\(f_\alpha\). By \eqref{eq:Hlim} its image in \([X_\kappa,E]\) is
\((u,0)\). So \(f\) is given by a family \((c_\beta)_{\beta<\kappa}\) of elements of~\(N\). The restriction of \(f\) to \(X_\alpha\) is \(f_\alpha\) if
and only if there is a \(y_\alpha\in L\) with \(c_\beta+c^\alpha_\beta=y_\alpha(\beta)\) for all \(\beta<\alpha\). These are the
equations~\eqref{eq:data}, which have no solution by Lemma~\ref{lem:parity}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let \(W\) be a weak colimit of \((X_\alpha)_{\alpha<\kappa}\) in \(\Hotc\) for which all maps \(\varinjlim\pi_n(X_\alpha)\to\pi_n(W)\) are
bijective. The inclusions \(X_\alpha\to X_\kappa\) factor through a map \(g\colon W\to X_\kappa\). Every compact subset of \(X_\kappa\) lies in
some~\(X_\alpha\), so \(\varinjlim\pi_n(X_\alpha)\to\pi_n(X_\kappa)\) is bijective too. Hence \(g\) is an isomorphism in \(\Hotc\), and \(X_\kappa\) is
also a weak colimit of the \(X_\alpha\). This contradicts Proposition~\ref{prop:notonto}.

Now let \(\kappa\) be a limit ordinal of countable cofinality, \(D\colon\kappa\to\Hotc\) a diagram and \(\alpha_0<\alpha_1<\cdots\) a sequence with the
supremum~\(\kappa\). The mapping telescope \(T\) of \(D_{\alpha_0}\to D_{\alpha_1}\to\cdots\) has the homotopy groups
\(\varinjlim\pi_n(D_\alpha)\). Let \(Z\) be a pointed connected space. Maps \(D_{\alpha_i}\to Z\) together with homotopies which show that their classes
are compatible define a map \(T\to Z\). So \([T,Z]\to\varprojlim_i[D_{\alpha_i},Z]=\varprojlim_{\alpha<\kappa}[D_\alpha,Z]\) is surjective, and
\(T\) is a weak colimit of~\(D\).
\end{proof}

\begin{remark}[The obstruction]\label{rem:BK}
Let \(L_\alpha\) be the group of the graphs \(y\in L\) with \(y(\beta)=\emptyset\) for all \(\beta<\alpha\). For \(\alpha<\alpha'<\alpha''\) let
\(\Delta_{\alpha\alpha'\alpha''}\in L_\alpha\) be the triangle with these vertices. The triangles form a cocycle, and its class in
\(\varprojlim^2L_\alpha\) is not~\(0\). Otherwise there would be graphs \(z_{\alpha\alpha'}\in L_\alpha\) with
\(\Delta_{\alpha\alpha'\alpha''}=z_{\alpha'\alpha''}+z_{\alpha\alpha''}+z_{\alpha\alpha'}\). Let \(y_\alpha=\Delta_{01\alpha}+z_{1\alpha}\) for
\(\alpha>1\) and \(y_1=0\). For \(1\le\alpha<\alpha'\) we would have \(y_\alpha+y_{\alpha'}=\Delta_{0\alpha\alpha'}+z_{\alpha\alpha'}\). So for
\(\beta<\alpha\) the sets \(c^\alpha_\beta+y_\alpha(\beta)\) and \(c^{\alpha'}_\beta+y_{\alpha'}(\beta)\) would be equal, and they would form a family
\((c_\beta)\) that does not exist by Lemma~\ref{lem:parity}.

This is an elementary proof of a case of a theorem of Mitchell. In the standard projective resolution of the constant inverse system \(\FF_2\) the terms
of degree \(1\) and \(0\) at \(\alpha\) are the group of the finite graphs and the group of the finite sets of vertices on \([\alpha,\kappa)\). So
\((L_\alpha)\) is the second syzygy, and the class of the triangles is \(0\) if and only if the constant system has projective dimension at
most~\(1\). Mitchell showed that the projective dimension is \(n+1\) if \(\kappa\) has the cofinality \(\aleph_n\) with a finite \(n\), and that it is
infinite otherwise \cite[Corollary~36.9]{Mitchell1972}. The same is true for all directed sets \cite[Theorem~A]{Mitchell1973}; see also
\cite[Theorem~2.13]{Bergfalk2021}.

The class of the triangles comes from a differential in the spectral sequence of Bousfield and Kan. Let \(p=1\). Then \(\pi_1(Y)=V\), and \(\pi_{q+1}(Y)\) is the
\(V\)-module \(M=L\oplus N\) on which \(v\in V\) operates by \((y,n)\mapsto(y,n+v\cdot y)\). By means of \(u_\alpha\) it is a local system
on~\(X_\alpha\). The pointed homotopy classes \(X_\alpha\to Y\) over \(u_\alpha\) are the elements of \(H^{q+1}(X_\alpha,*;M)\), and the spectral
sequence is
\[
  \varprojlim\nolimits^iH^j(X_\alpha,*;M)\Longrightarrow H^{i+j}(X_\kappa,*;M).
\]
Its differential \(d_2\) sends \((f_\alpha)\in\varprojlim H^{q+1}(X_\alpha,*;M)\) to an element of \(\varprojlim^2H^q(X_\alpha,*;M)\). Now \(f_\alpha\)
is given by the cochain with the values \((0,c^\alpha_\beta)\) on the cells of dimension \(q+1\), and for \(\alpha<\alpha'\) the difference of these
cochains is the coboundary of the cochain with the value \((\Delta_{0\alpha\alpha'},0)\) on the cell \(S^q\) and \(0\) on the other cells. So
\(d_2((f_\alpha))\) is given by the cochains with the values \((\Delta_{\alpha\alpha'\alpha''},0)\) on~\(S^q\). If \((y,n)\) is the value of a cocycle
of degree \(q\) on \(S^q\), then \(t_\beta\cdot y=0\) for all \(\beta<\alpha\), that is, \(y\in L_\alpha\). In this way we obtain homomorphisms
\(H^q(X_\alpha,*;M)\to L_\alpha\). They send \(d_2((f_\alpha))\) to the class of the triangles. Hence \(d_2((f_\alpha))\ne0\).
\end{remark}

\subsection{Consequences}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let \(\cG\) be a set of objects of \(\Hotc\) that jointly reflects isomorphisms, and let \(\kappa\) be an uncountable regular cardinal such that every
\(S\in\cG\) is homotopy equivalent to a complex with fewer than \(\kappa\) cells. We show that \(\cG\) is not \(\kappa\)-bounded. Since \(\kappa\) is
regular, the image of every map from such a complex to \(X_\kappa\) lies in some~\(X_\alpha\), and the same is true for homotopies. So
\(\varinjlim[S,X_\alpha]\to[S,X_\kappa]\) is bijective for all \(S\in\cG\). If \(W\) is a \(\cG\)-privileged weak colimit of
\((X_\alpha)_{\alpha<\kappa}\), then the map \(g\colon W\to X_\kappa\) as above induces bijections \([S,W]\to[S,X_\kappa]\). Therefore it is an
isomorphism, and \(X_\kappa\) is a weak colimit, in contradiction to Proposition~\ref{prop:notonto}.
\end{proof}

\begin{remark}\label{rem:connected}
If \(p,q>m\), then the spaces \(X_\alpha\), \(X_\kappa\) and \(Y\) are \(m\)-connected. So Theorem~\ref{thm:A} also holds in the homotopy category
of pointed \(m\)-connected spaces. If \(p=q=1\), then \(X_\alpha\) is a two-dimensional complex with a contractible universal covering, and
\(\pi_n(Y)=0\) for \(n>2\). So the theorem also holds in the homotopy category of pointed connected spaces whose homotopy groups
vanish in all degrees \(n>2\). The corresponding category with \(n>1\) is the category of groups, and there every chain has a colimit, which is the
direct limit of the groups.
\end{remark}

Let \(\lambda\) be a regular cardinal. Let \(\Hot_*\) be the homotopy category of pointed spaces, and let \(\Hot_*^\lambda\) be
its full subcategory of the complexes with fewer than \(\lambda\) cells. For a pointed space \(X\) let \(E_\lambda(X)\) be the functor \([-,X]\) from
\((\Hot_*^\lambda)^{\mathrm{op}}\) to sets. This is Rosick\'y's functor \(E_\lambda\) for the model category of pointed simplicial sets. For
simplicial sets without base points it is defined in the same way.

\begin{corollary}\label{cor:rosicky}
Let \(\lambda\) be an uncountable regular cardinal. The functor \(E_\lambda\) is not full, neither for pointed spaces nor for spaces without base
point.
\end{corollary}

\begin{proof}
Let \(\kappa=\lambda\) in Proposition~\ref{prop:notonto}, with \(p\ge2\). The spaces \(X_\alpha\) with \(\alpha<\lambda\) have fewer than \(\lambda\)
cells, and as in the proof of Theorem~\ref{thm:B} we have \(E_\lambda(X_\lambda)=\varinjlim E_\lambda(X_\alpha)\). By Yoneda's lemma the natural
transformations \(E_\lambda(X_\lambda)\to E_\lambda(Y)\) are the elements of \(\varprojlim[X_\alpha,Y]\). The element \((f_\alpha)\) does not come from a map
\(X_\lambda\to Y\). Since \(Y\) is simply connected and the \(X_\alpha\) are connected, pointed and free homotopy classes of maps \(X_\alpha\to Y\) are the
same for all \(\alpha\le\lambda\), and the second case follows as well.
\end{proof}

\section{Directed sets and finite subcomplexes}\label{sec:directed}

We now replace the ordinal \(\kappa\) by a directed set~\(D\), for example by the set of the finite subcomplexes of a complex. If \(D\) has a countable
cofinal subset, then it has a greatest element or a cofinal sequence \(d_0<d_1<\cdots\), and every diagram \(D\to\Hotc\) has a weak colimit that is
privileged for the spheres; for a sequence this is the telescope, as in the proof of Theorem~\ref{thm:A}. In all other cases there is a diagram without
such a weak colimit. We prove this with graphs again. Lemma~\ref{lem:parity} is not sufficient, because its proof uses that every countable
subset has an upper bound.

For \(d\in D\) let \(D_{\ge d}\) be the set of all \(e\in D\) with \(e\ge d\). For a finite graph \(z\) on \(D\) let \(\partial z\) be the set of the
vertices of odd degree. It has an even number of elements, and \(\partial(z+z')=\partial z+\partial z'\).

\begin{lemma}\label{lem:directed}
Let \(D\) be a directed set without a countable cofinal subset, and let \(o\in D\). There is no family \((z_d)_{d\in D}\) of finite graphs on \(D\) such
that
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{dir:boundary} \(\partial z_d=\{o\}+\{d\}\) for all \(d\in D\), and
\item\label{dir:edges} all edges of \(z_d+z_{d'}\) are contained in \(D_{\ge d}\) if \(d\le d'\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that there is such a family. Since \(D\) has no greatest element, there is a countable set \(A\subset D\) that contains \(o\) and, with
every~\(a\), the ends of all edges of \(z_a\) and an element that is not \(\le a\). Since \(A\) is not cofinal, there is a \(g\in D\) with \(g\not\le a\)
for all \(a\in A\). Let \(w\) be the graph that consists of the edges of \(z_g\) with both ends in~\(A\).

Let \(a\in A\). We show that all edges of \(z_a+w\) are contained in~\(D_{\ge a}\). Choose \(b\in D\) with \(b\ge a\) and \(b\ge g\).
By~\ref{dir:edges} the edges of \(z_a+z_b\) are contained in \(D_{\ge a}\), and the edges of \(z_b+z_g\) are contained in \(D_{\ge g}\), a set that
contains no element of~\(A\). So all edges of the sum \(z_a+z_g\) with both ends in \(A\) are contained in \(D_{\ge a}\), and these are the edges
of~\(z_a+w\).

Let \(S=\{o\}+\partial w\). This is a subset of \(A\) with an odd number of elements. By~\ref{dir:boundary} we have \(\partial(z_a+w)=\{a\}+S\), so
every element of \(S\) is \(\ge a\). This is true for all \(a\in A\). So the elements of \(S\) are greatest elements of~\(A\). But \(A\) has no greatest
element, and \(S\) is not empty.
\end{proof}

As in Remark~\ref{rem:BK} the lemma shows that the class of the triangles in \(\varprojlim^2L_d\) is not \(0\), where \(L_d\) is the group of the even
finite graphs on~\(D_{\ge d}\). So it contains a case of Mitchell's theorem on directed sets \cite[Theorem~A]{Mitchell1973}.

\begin{proposition}\label{prop:directed}
Let \(D\) be a directed set without a countable cofinal subset, and let \(p,q\ge1\). For \(d\in D\) let
\(X_d=\bigl(\bigvee_{e\le d}S^p\bigr)\times S^q\), and let \(X_D=\bigl(\bigvee_{e\in D}S^p\bigr)\times S^q\). There is a connected space \(Y'\) whose
homotopy groups have at most \(|D|\) elements, such that the map \([X_D,Y']\to\varprojlim_{d\in D}[X_d,Y']\) is not surjective. Hence the diagram
\((X_d)_{d\in D}\) has no weak colimit in \(\Hotc\) that is privileged for the spheres.
\end{proposition}

\begin{proof}
Let \(\Gamma\) be the group of all finite graphs on~\(D\), let \(L\subset\Gamma\) be the subgroup of the even graphs, and let \(V\) be the vector space
over \(\FF_2\) with the basis \((t_e)_{e\in D}\). For a finite graph \(y\) let \(t_e\cdot y\) be the graph that consists of the edges of \(y\) that are
not contained in~\(D_{\ge e}\). This gives a bilinear map \(V\times L\to\Gamma\). Let \(Y'\) be the homotopy fibre of the map
\(K(V,p)\times K(L,q+1)\to K(\Gamma,p+q+1)\) that belongs to it. Everything in Section~\ref{ssec:test} is true for this bilinear map in place of
\(V\times L\to N\), with the same proofs. Let \(u_d\in H^p(X_d;V)\) be the class with the value \(t_e\) on the \(e\)-th sphere~\(S^p\). As in the
proof of Proposition~\ref{prop:notonto}, the classes in \([X_d,Y']\) over \((u_d,0)\) correspond to the elements of \(\prod_{e\le d}\Gamma\) modulo the
families \((t_e\cdot y)_{e\le d}\) with \(y\in L\).

We fix an element \(o\in D\). For \(d\ne o\) let \(k_d\) be the graph with the single edge \(\{o,d\}\), and let \(k_o=\emptyset\). Let
\(f_d\in[X_d,Y']\) be the class over \((u_d,0)\) that is given by the family \((t_e\cdot k_d)_{e\le d}\). Let \(d<d'\). The graph
\(y=k_d+k_{d'}+\{\{d,d'\}\}\) is a triangle or empty, so it is even. For \(e\le d\) the edge \(\{d,d'\}\) is contained in \(D_{\ge e}\), and therefore
\(t_e\cdot k_d+t_e\cdot k_{d'}=t_e\cdot y\). So the restriction of \(f_{d'}\) to \(X_d\) is~\(f_d\), and the \(f_d\) define an element of
\(\varprojlim[X_d,Y']\).

Suppose that there is a class \(f\in[X_D,Y']\) with the restrictions~\(f_d\). As before it is given by a family \((c_e)_{e\in D}\) in \(\Gamma\), and for
every \(d\) there is a graph \(z_d\in k_d+L\) with \(t_e\cdot z_d=c_e\) for all \(e\le d\). Then \(\partial z_d=\partial k_d=\{o\}+\{d\}\). For
\(d\le d'\) we have \(t_d\cdot z_d=c_d=t_d\cdot z_{d'}\), so all edges of \(z_d+z_{d'}\) are contained in~\(D_{\ge d}\). This contradicts
Lemma~\ref{lem:directed}. The last statement follows as in the proof of Theorem~\ref{thm:A}.
\end{proof}

\begin{corollary}\label{cor:finite}
Let \(I\) be an uncountable set, let \(p,q\ge1\), and let \(X=\bigl(\bigvee_{i\in I}S^p\bigr)\times S^q\). There is a connected space \(Y'\) with homotopy
groups of cardinality at most \(|I|\), such that the map
\[
  [X,Y']\longrightarrow\varprojlim_K\,[K,Y']
\]
is not surjective, where \(K\) runs through the finite subcomplexes of~\(X\). Hence the functor \(E_{\aleph_0}\) is not full, neither for pointed spaces
nor for spaces without base point.
\end{corollary}

\begin{proof}
Let \(D\) be the set of the finite subsets of~\(I\), ordered by inclusion. It has the cardinality of \(I\), so we can take \(X=X_D\). A countable set of
finite subsets of \(I\) has a countable union, so it is not cofinal. The \(X_d\) are finite subcomplexes of \(X_D\), and every finite subcomplex is
contained in one of them. So the first statement follows from Proposition~\ref{prop:directed}. The second one follows from the first with \(p\ge2\), as in
the proof of Corollary~\ref{cor:rosicky}.
\end{proof}

This answers two questions. Warner asks whether for connected complexes \(X\) and \(Z\) the map \([X,Z]\to\varprojlim[K,Z]\) is always surjective, and he
writes that what happens in general has yet to be decided \cite[p.~5-93]{Warner2022}. Rosick\'y left open whether simplicial sets are \(\aleph_0\)-Brown
\cite[5.11(1)]{Rosicky2005}. They are not, because this property includes that \(E_{\aleph_0}\) is full.

The map \([X,Z]\to\varprojlim[K,Z]\) is surjective if \(X\) has only countably many cells, by the telescope, or if the homotopy groups of \(Z\) are
countable \cite[p.~5-92]{Warner2022}. The corollary with \(|I|=\aleph_1\) shows that neither bound can be raised. The case of countably many cells is
Step~1 in Sullivan's note to \cite[Proposition~3.1]{Sullivan2005}. The step is formulated there for all complexes; for uncountable ones it needs a
condition on~\(Z\). Proposition~3.1 itself is about finite homotopy groups and holds for all complexes: \(Z\) can be represented by a Kan complex with
finitely many simplices in every dimension, and an inverse limit of non-empty finite sets is not empty. For spectra the map is always surjective, by a
theorem of Adams; see \cite[Theorem~6.1]{Christensen1998}.

\section{Spaces without base point}\label{sec:free}

In this section \([X,Y]\) denotes the set of homotopy classes of maps without base points, that is, of morphisms in~\(\Hot\). The following theorem is
due to Arlin and Christensen \cite[Theorem~3.1]{ArlinChristensen2023}, who prove (b) for \(p=1\) with the theory of graphs of groups.

\begin{theorem}[Arlin and Christensen]\label{thm:free}
Let \(\kappa\) be an ordinal of uncountable cofinality.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{free:a} The set of the spheres \(S^n\), \(n\ge0\), is not \(\kappa\)-bounded in~\(\Hot\).
\item\label{free:b} Let \(p\ge1\). The chain of the wedges \(A_\alpha=\bigvee_{\beta<\alpha}S^p\), \(\alpha<\kappa\), has no weak colimit in \(\Hot\) that is
privileged for the spheres.
\end{enumerate}
\end{theorem}

Of course \ref{free:b} implies~\ref{free:a}. But \ref{free:a} also follows at once from Theorem~\ref{thm:A}: a weak colimit in \(\Hot\) of the chain
\((X_\alpha)\) with \(p,q\ge2\) that is privileged for the spheres is connected and simply connected, so it is isomorphic to \(X_\kappa\) as above,
and since \(Y\) is simply connected, Proposition~\ref{prop:notonto} is also true for free homotopy classes.

\begin{proof}[Proof of \ref{free:b}]
Let \(Y=Y_{p,0}\). First we show that \([A_\kappa,Y]\to\varprojlim[A_\alpha,Y]\) is not surjective. Let \(u_\alpha\in H^p(A_\alpha;V)\) be the class with
the value \(t_\beta\) on the \(\beta\)-th sphere. By the last statement of Lemma~\ref{lem:classes}, with \(q=0\), the classes in \([A_\alpha,Y]\)
over \((u_\alpha,0)\) correspond to the elements of \(H^p(A_\alpha;N)/(u_\alpha\cup L)\), and this is again the group~\eqref{eq:quotient}. The rest of
the proof of Proposition~\ref{prop:notonto} applies without change.

Now let \(W\) be a weak colimit of the \(A_\alpha\) in \(\Hot\) that is privileged for the spheres. We show that it is isomorphic to~\(A_\kappa\),
which gives a contradiction. The inclusions \(A_\alpha\to A_\kappa\) factor through a map \(g\colon W\to A_\kappa\), and \(g\) induces
bijections \([S^n,W]\to[S^n,A_\kappa]\) for all \(n\ge0\), since every compact subset of \(A_\kappa\) lies in some~\(A_\alpha\). In particular \(W\) is
connected. If \(p\ge2\), then \([S^1,W]\) has only one element, so \(W\) is simply connected, and \(g\) induces isomorphisms of the homotopy
groups.

Let \(p=1\). For \(n\ge2\) the set \([S^n,W]\) has only one element, so \(\pi_n(W)=0\). Let \(\Pi=\pi_1(W)\), let \(F=\pi_1(A_\kappa)\) be the free group
with the generators \(x_\beta\), \(\beta<\kappa\), and let \(F_\alpha\) be the subgroup generated by the \(x_\beta\) with \(\beta<\alpha\). The map \(g\) is
given by a homomorphism \(h\colon\Pi\to F\), and we have to show that \(h\) is bijective. It is injective, because it induces a bijection between the
sets of the conjugacy classes. The maps \(A_\alpha\to W\) are given by homomorphisms \(j_\alpha\colon F_\alpha\to\Pi\). There are elements
\(g_\alpha\in F\) with
\[
  h(j_\alpha(x))=g_\alpha xg_\alpha^{-1}\qquad(x\in F_\alpha),
\]
and for \(\alpha<\alpha'\) there is a \(w\in\Pi\) with \(j_{\alpha'}(x)=wj_\alpha(x)w^{-1}\) for all \(x\in F_\alpha\). So
\(g_{\alpha'}^{-1}h(w)g_\alpha\) commutes with all elements of~\(F_\alpha\). For \(\alpha\ge2\) only the element \(1\) of \(F\) has this
property, since the centralizers of \(x_0\) and of \(x_1\) in \(F\) are the groups generated by \(x_0\) and by~\(x_1\). Hence
\(g_{\alpha'}=h(w)g_\alpha\), and the coset \(h(\Pi)g_\alpha\) is the same for all \(\alpha\ge2\). Let \(h(\Pi)g\) be this coset. As
\(h(\Pi)\) contains \(g_\alpha F_\alpha g_\alpha^{-1}\), it contains \(gF_\alpha g^{-1}\) for all \(\alpha\), and so \(h(\Pi)=F\).
\end{proof}

For \(p=1\) the space \(Y_{1,0}\) is the classifying space of the group \(V\times L\times N\) with the multiplication
\((v,y,n)(v',y',n')=(v+v',\,y+y',\,n+n'+v\cdot y')\), which is nilpotent of class~\(2\). The class \(f_\alpha\) is given by the homomorphism with
\(x_0\mapsto(t_0,0,\{\alpha\})\) and \(x_\beta\mapsto(t_\beta,0,0)\) for \(0<\beta<\alpha\), and the conjugation with \((0,y,0)\) sends \((t_\beta,0,n)\)
to \((t_\beta,0,n+y(\beta))\).

\section{Abelian groups and spectra}\label{sec:groups}

In this section we deduce Theorem~\ref{thm:C}, and the conjecture for regular cardinals, from the theorem of Bazzoni and
\v{S}\v{t}ov\'{\i}\v{c}ek. We need two lemmas on higher inverse limits. The first one will be used again in Section~\ref{sec:size}.

\begin{lemma}\label{lem:lim2}
Let \((F_\alpha)_{\alpha<\kappa}\) be a chain of abelian groups with the direct limit \(F\), and let \(A\) be an abelian group. The cokernel of the
map \(\Ext(F,A)\to\varprojlim\Ext(F_\alpha,A)\) is isomorphic to \(\varprojlim^2\Hom(F_\alpha,A)\).
\end{lemma}

\begin{proof}
Let \(C_\bullet\) be the complex with the terms \(C_i=\bigoplus_{\beta_0<\cdots<\beta_i}F_{\beta_0}\) for \(i\ge0\). It is a resolution of
\(F\), because it is the direct limit of the analogous complexes for the chains \((F_\beta)_{\beta\le\alpha}\), and a chain with a last term has
a contractible complex. Let \(0\to A\to I\to I'\to0\) be an exact sequence with injective groups \(I\) and~\(I'\). The complex
that computes \(\varprojlim^i\Hom(F_\alpha,I)\) is \(\Hom(C_\bullet,I)\). So these groups are \(0\) for \(i>0\), and for \(i=0\) one obtains
\(\Hom(F,I)\). The same is true for~\(I'\). Let \(K_\alpha\) be the
image of \(\Hom(F_\alpha,I)\) in \(\Hom(F_\alpha,I')\). The exact sequences
\begin{gather*}
  0\longrightarrow\Hom(F_\alpha,A)\longrightarrow\Hom(F_\alpha,I)\longrightarrow K_\alpha\longrightarrow0,\\
  0\longrightarrow K_\alpha\longrightarrow\Hom(F_\alpha,I')\longrightarrow\Ext(F_\alpha,A)\longrightarrow0
\end{gather*}
give an isomorphism \(\varprojlim^1K_\alpha\cong\varprojlim^2\Hom(F_\alpha,A)\) and an exact sequence
\[
  \Hom(F,I')\longrightarrow\varprojlim\Ext(F_\alpha,A)\longrightarrow\varprojlim\nolimits^1K_\alpha\longrightarrow0.
\]
Its first map is the composite of the surjective map \(\Hom(F,I')\to\Ext(F,A)\) with the map of the lemma.
\end{proof}

Let \(\kappa\) be an uncountable regular cardinal, let \(p\) be a prime number, and let \(\ZZ_{(p)}\) be the local ring of \(\ZZ\) at~\(p\). An exact
sequence of \(\ZZ_{(p)}\)-modules is \emph{\(\kappa\)-pure} if it remains exact under \(\Hom(Q,-)\) for all modules \(Q\) with fewer than
\(\kappa\) generators and relations. A module \(R\) is \emph{\(\kappa\)-pure projective} if \(\Hom(R,-)\) is exact on all \(\kappa\)-pure sequences;
direct sums of such modules \(Q\) have this property. Let \(\PExt^i_\kappa\) be the derived functors of \(\Hom\) that are computed with
\(\kappa\)-pure resolutions by \(\kappa\)-pure projective modules. The \(\kappa\)-pure projective dimension is defined with these resolutions, too.

\begin{lemma}\label{lem:pext}
Let \((P_\beta)_{\beta<\kappa}\) be a chain of \(\ZZ_{(p)}\)-modules with \(|P_\beta|<\kappa\), and let \(P\) be its direct limit. Then
\(\PExt^i_\kappa(P,G)\cong\varprojlim^i\Hom(P_\beta,G)\) for every \(\ZZ_{(p)}\)-module \(G\) and all \(i\ge0\).
\end{lemma}

\begin{proof}
The complex
\[
  \cdots\longrightarrow\bigoplus_{\beta_0<\beta_1}P_{\beta_0}\longrightarrow\bigoplus_{\beta_0}P_{\beta_0}\longrightarrow P\longrightarrow0
\]
is the direct limit of the analogous complexes for the chains \((P_\beta)_{\beta\le\alpha}\) with \(\alpha<\kappa\), which are contractible. As
\(\kappa\) is regular, \(\Hom(Q,-)\) commutes with this direct limit if \(Q\) has fewer than \(\kappa\) generators and relations. So the complex is
a \(\kappa\)-pure resolution of \(P\) by \(\kappa\)-pure projective modules. If one applies
\(\Hom(-,G)\) to it, one obtains the complex that computes \(\varprojlim^i\Hom(P_\beta,G)\).
\end{proof}

For an ordinal \(\beta\) let \(P_\beta\) be the abelian group with the generators \([\beta_1,\dots,\beta_n]\) for all \(n\ge0\) and all sequences
\(\beta>\beta_1>\dots>\beta_n\) of ordinals, and with the relations
\[
  p\,[\beta_1,\dots,\beta_n]=[\beta_1,\dots,\beta_{n-1}]\quad(n\ge1),\qquad p\,[\,]=0.
\]
These are the groups of Walker; the generator \([\,]\) of \(P_\beta\) is denoted by \(\beta\) in
\cite[Construction~1.7]{BazzoniStovicek2013}. For \(\beta<\gamma\) the evident map \(P_\beta\to P_\gamma\) is injective, and for a limit ordinal
\(\gamma\) the group \(P_\gamma\) is the union of the \(P_\beta\) with \(\beta<\gamma\).

\begin{theorem}[Bazzoni and \v{S}\v{t}ov\'{\i}\v{c}ek {\cite[Theorem~2.5]{BazzoniStovicek2013}}]\label{thm:BS}
Let \(\kappa\) be an uncountable regular cardinal. The \(\kappa\)-pure projective dimension of the \(\ZZ_{(p)}\)-module \(P_\kappa\) is at least~\(2\).
\end{theorem}

\begin{corollary}\label{cor:ext}
Let \(\kappa\) be an uncountable regular cardinal. There is an abelian group \(G\) for which the map
\(\Ext(P_\kappa,G)\to\varprojlim_{\beta<\kappa}\Ext(P_\beta,G)\) is not surjective.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:BS} there is a \(\ZZ_{(p)}\)-module \(G\) with \(\PExt^2_\kappa(P_\kappa,G)\ne0\). Since \(|P_\beta|<\kappa\) for \(\beta<\kappa\), the
claim follows from Lemmas \ref{lem:pext} and~\ref{lem:lim2}.
\end{proof}

\begin{theorem}\label{thm:EM}
Let \(\kappa\) be an uncountable regular cardinal and \(n\ge2\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{EM:spaces} The chain \((K(P_\beta,n))_{\beta<\kappa}\) has no weak colimit in \(\Hotc\) that is privileged for the spheres.
\item\label{EM:spectra} The chain \((HP_\beta)_{\beta<\kappa}\) has no weak colimit \(W\) in the stable homotopy category for which
\(\varinjlim\pi_i(HP_\beta)\to\pi_i(W)\) is bijective for all \(i\in\ZZ\).
\end{enumerate}
\end{theorem}

\begin{proof}
A weak colimit as in the theorem would be isomorphic to \(K(P_\kappa,n)\), respectively to~\(HP_\kappa\). Let \(P\) be an abelian group. The space
\(K(P,n)\) can be obtained from a Moore space with the cells in dimension \(n\) and \(n+1\) by attaching cells of dimension at least~\(n+2\). So
\(H_{n+1}(K(P,n))=0\), and \([K(P,n),K(G,n+1)]=H^{n+1}(K(P,n);G)=\Ext(P,G)\). In the same way \([HP,\Sigma HG]=\Ext(P,G)\). These isomorphisms are
natural in~\(P\). So the maps
\[
  [K(P_\kappa,n),K(G,n+1)]\to\varprojlim[K(P_\beta,n),K(G,n+1)],\qquad [HP_\kappa,\Sigma HG]\to\varprojlim[HP_\beta,\Sigma HG]
\]
are not surjective for the group \(G\) of Corollary~\ref{cor:ext}.
\end{proof}

Part \ref{EM:spectra} is Theorem~\ref{thm:C}. Part \ref{EM:spaces} is the conjecture of Arlin and Christensen, for every uncountable regular
cardinal. As in the proof of Corollary~\ref{cor:rosicky} we obtain:

\begin{corollary}\label{cor:rosicky-spectra}
Let \(\lambda\) be an uncountable regular cardinal. The functor \(X\mapsto[-,X]\) from the stable homotopy category to the category of functors on
the spectra with fewer than \(\lambda\) cells is not full.\qed
\end{corollary}

\section{The size of the test spaces}\label{sec:size}

In this section we prove Theorem~\ref{thm:D}. That \ref{D:a} implies \ref{D:b} is an averaging argument. Bergfalk and Lambie-Hanson use it in the
same way for the cohomology of ordinals \cite[Theorem~3.9]{BergfalkLambieHanson2019}. For the converse we assume that \ref{D:a} is false and
construct a chain of abelian groups \(G_\alpha\) for which \(\Ext(G_\kappa,A_\mu)\to\varprojlim\Ext(G_\alpha,A_\mu)\) is not surjective. By
Lemma~\ref{lem:lim2} this means that \(\varprojlim^2\Hom(G_\alpha,A_\mu)\ne0\). The groups \(G_\alpha\) are made from the functions on
\([\alpha,\kappa)\) with values in a fixed group, and the point is that the homomorphisms from such a group of functions to \(A_\mu\) are given by
ultrafilters. For \(\mu=\aleph_0\) and \(A_\mu=\ZZ\) this is Eda's generalization of a theorem of {\L}o\'s \cite[Corollary~2, p.~189]{Eda1982}. For
larger \(\mu\) Eda has proved a similar theorem on modules over suitable rings \cite[Theorem~1.5]{Eda1990}, and a method of Corner makes it
possible to replace these modules by abelian groups.

\subsection{Averages}

\begin{proof}[Proof of \ref{D:a}\(\Rightarrow\)\ref{D:b}]
Let \(\mathcal U\) be an ultrafilter as in~\ref{D:a}. We can assume that \(Y\) is a minimal Kan complex. By induction it has at most \(\mu\)
simplices in every dimension, since in a minimal complex there are at most \(|\pi_n(Y)|\) simplices of dimension \(n\) with a given boundary. If \(g\)
is a function with values in a set of at most \(\mu\) elements that is defined on some \([\alpha,\kappa)\), then there is exactly one value that
\(g\) takes on a set in~\(\mathcal U\). We denote it by \(\lim_{\mathcal U}g(\beta)\).

Let \(f_\alpha\colon X_\alpha\to Y\) be pointed maps whose classes are compatible. For \(\alpha\le\beta\) choose a pointed homotopy \(h_{\alpha\beta}\) from
\(f_\alpha\) to the composite of \(X_\alpha\to X_\beta\) with~\(f_\beta\). An \(n\)-simplex \(x\) of \(X_\kappa\) comes from an \(n\)-simplex of
some \(X_\alpha\). Let \(x_\beta\) be the image of the latter in \(X_\beta\), for \(\beta\ge\alpha\), and put
\[
  f(x)=\lim\nolimits_{\mathcal U}f_\beta(x_\beta).
\]
This does not depend on the choices, and it is compatible with the face and degeneracy operators. So \(f\colon X_\kappa\to Y\) is a map of simplicial
sets. In the same way \(h_\alpha(z)=\lim_{\mathcal U}h_{\alpha\beta}(z)\) defines a map \(h_\alpha\colon X_\alpha\times\Delta^1\to Y\). It is a
homotopy from \(f_\alpha\) to the restriction of~\(f\).

For spectra one uses sequential spectra of pointed simplicial sets. One can assume that the \(X_\alpha\) are cofibrant; then their direct limit is
cofibrant too. The spectrum \(Y\) is stably equivalent to an \(\Omega\)-spectrum of Kan complexes with at most \(\mu\) simplices in every dimension:
take a spectrum with at most \(\mu\) cells that is stably equivalent to \(Y\), and apply to it the usual functor \(\varinjlim_k\Omega^k\mathrm{Ex}^\infty(-)_{n+k}\).
Then \(f\) and \(h_\alpha\) can be defined by the same formulas in every level, and they are compatible with the structure maps.
\end{proof}

It is clear that \ref{D:b} implies \ref{D:c}, with \(Y=K(A_\mu,3)\) or \(Y=\Sigma HA_\mu\).

\subsection{Homomorphisms given by ultrafilters}

Let \(p\) be a prime number, let \(\Lambda\) be \(\ZZ\) or \(\ZZ_{(p)}\), let \(\mu\) be an infinite cardinal and \(S\) a set. We write \(\Lambda^S\) for the group of all functions
\(S\to\Lambda\). For a \(\mu^+\)-complete ultrafilter \(\mathcal U\) on \(S\) let \(\mathcal U(m)\) be the value that \(m\in\Lambda^S\) takes on a set
in~\(\mathcal U\). It exists because \(\Lambda\) is countable, and \(m\mapsto\mathcal U(m)\) is a homomorphism \(\Lambda^S\to\Lambda\). For different
ultrafilters \(\mathcal U_1,\dots,\mathcal U_r\) these homomorphisms are linearly independent, because there is a set in \(\mathcal U_1\) that
belongs to none of the others. The proof of the following lemma is that of Eda, who treats the case \(\mu=\aleph_0\) \cite[Lemmas 1 and~2, p.~188]{Eda1982}.

\begin{lemma}\label{lem:ultra}
Let \(T\) be a set with \(\mu\) elements and \(\psi\colon\Lambda^S\to\Lambda\) a homomorphism with the following property: if \((m_t)_{t\in T}\) is
a family of functions on \(S\) with disjoint supports, then \(\psi(m_t)=0\) for all but finitely many \(t\), and
\(\psi(\sum_tm_t)=\sum_t\psi(m_t)\). Then \(\psi\) is a linear combination of homomorphisms \(\mathcal U(-)\) for \(\mu^+\)-complete
ultrafilters \(\mathcal U\) on~\(S\).
\end{lemma}

\begin{proof}
Let \(\cN\) be the set of all \(B\subset S\) such that \(\psi(m)=0\) for all \(m\) with support in~\(B\). By assumption the union of at most \(\mu\) sets
in \(\cN\) belongs to \(\cN\), since one can make the sets disjoint, and there is no infinite family of disjoint sets outside~\(\cN\). Call a set
\(B\notin\cN\) small if it is not the union of two disjoint sets outside~\(\cN\). Every set outside \(\cN\) contains a small one; otherwise one could
divide it again and again and would find infinitely many disjoint sets outside~\(\cN\). Let \(B_1,\dots,B_r\) be a maximal family of disjoint small sets.
The complement of their union belongs to~\(\cN\). The sets \(D\subset S\) with \(B_i\setminus D\in\cN\) form an ultrafilter \(\mathcal U_i\),
because \(B_i\) is small, and \(\mathcal U_i\) is \(\mu^+\)-complete. Let \(m\in\Lambda^S\). There is a set \(D_i\subset B_i\) in \(\mathcal U_i\) on
which \(m\) has the constant value \(\mathcal U_i(m)\). If \(1_D\) denotes the characteristic function of a set \(D\), then
\[
  \psi(m)=\sum_i\psi(m\,1_{B_i})=\sum_i\psi(m\,1_{D_i})=\sum_i\mathcal U_i(m)\,\psi(1_{D_i})=\sum_i\mathcal U_i(m)\,\psi(1_{B_i}).\qedhere
\]
\end{proof}

\begin{corollary}[Eda {\cite[Corollary~2]{Eda1982}}; see also {\cite[Proposition~21]{Bergman2015}}]\label{cor:Z}
The group \(\Hom(\ZZ^S,\ZZ)\) is free, and the \(\omega_1\)-complete ultrafilters on \(S\) form a basis.
\end{corollary}

\begin{proof}
Let \(\psi\colon\ZZ^S\to\ZZ\) be a homomorphism, and let \(m_0,m_1,\dots\) be functions with disjoint supports. By Specker's theorem \cite[Satz~III, p.~134]{Specker1950} the homomorphism
\(\ZZ^{\mathbf N}\to\ZZ\), \((a_i)\mapsto\psi(\sum_ia_im_i)\), is of the form \((a_i)\mapsto\sum_ia_ib_i\) with \(b_i=0\) for all but finitely
many~\(i\). So \(\psi\) satisfies the assumption of Lemma~\ref{lem:ultra} with \(\mu=\aleph_0\).
\end{proof}

For a general \(\mu\) we first replace \(\ZZ\) by a module with operators. Let \(\Lambda=\ZZ_{(p)}\), let \(T\) be a set with \(\mu\) elements, and let \(M\)
be the free \(\Lambda\)-module with the basis \(([t])_{t\in T}\). Let \(J\) be the set of the following endomorphisms of~\(M\): for all \(t,t'\in T\)
the endomorphism \(e_{tt'}\) with \([t']\mapsto[t]\) and \([s]\mapsto0\) for \(s\ne t'\), and for one fixed \(t_0\in T\) the endomorphism
\(\varepsilon\) with \([t]\mapsto[t_0]\) for all~\(t\). A \emph{\(J\)-module} is a \(\Lambda\)-module with an endomorphism for every element of~\(J\),
and \(\Hom_J\) denotes the homomorphisms that commute with these endomorphisms. The module \(M^S\) of the functions \(S\to M\) is a \(J\)-module. With all
endomorphisms of \(M\) in place of \(J\), the following lemma is a case of Eda's theorem \cite[Theorem~1.5 and Examples~2.4(5)]{Eda1990}. The proof
shows that the \(\mu\) endomorphisms in \(J\) are enough.

\begin{lemma}\label{lem:J}
The \(\Lambda\)-module \(\Hom_J(M^S,M)\) is free, and the \(\mu^+\)-complete ultrafilters on \(S\) form a basis, where \(\mathcal U\) sends a function
\(S\to M\) to the value that it takes on a set in~\(\mathcal U\).
\end{lemma}

\begin{proof}
For \(m\in M^S\) let \(m_t\in\Lambda^S\) be the coefficient of~\([t]\). For every \(s\in S\) only finitely many \(m_t(s)\) are different from~\(0\), and
every family \((m_t)_{t\in T}\) with this property belongs to an element of~\(M^S\). Let \(\varphi\in\Hom_J(M^S,M)\). Since \(\varphi\) commutes with
the \(e_{tt'}\), there is one homomorphism \(\psi\colon\Lambda^S\to\Lambda\) with \(\varphi(a[t])=\psi(a)[t]\) for all \(a\in\Lambda^S\) and all~\(t\),
and the coefficient of \([t]\) in \(\varphi(m)\) is \(\psi(m_t)\). Hence only finitely many \(\psi(m_t)\) are different from~\(0\). Since
\(\varphi\) commutes with \(\varepsilon\), we have \(\psi(\sum_tm_t)=\sum_t\psi(m_t)\). So \(\psi\) satisfies the assumption of
Lemma~\ref{lem:ultra}. Conversely, the homomorphism \(M^S\to M\) that is given by a \(\mu^+\)-complete ultrafilter commutes with the elements of~\(J\).
\end{proof}

\subsection{From modules with operators to groups}

The following lemma is a variant of Corner's construction in \cite{Corner1989}. The idea is this. Corner has found five subgroups of a free
abelian group \(F\) with the property that only the homomorphisms \(\id_F\otimes\psi\colon F\otimes N\to F\otimes N'\) are compatible with them. One
of the subgroups can be changed in such a way that \(\psi\) also has to commute with the elements of~\(J\). Finally the five subgroups are written into one group
by means of \(p\)-adic integers, so that every homomorphism of this group is compatible with them.

\begin{lemma}\label{lem:corner}
There is an additive functor \(\bA\) from the category of torsion-free \(J\)-modules to the category of abelian groups such that \(|\bA(M)|=\mu\) and
such that \(\bA\colon\Hom_J(N,M)\to\Hom(\bA(N),\bA(M))\) is bijective for every torsion-free \(J\)-module~\(N\).
\end{lemma}

\begin{proof}
Let \(\rho_*,\rho_0,\dots,\rho_4\) be \(p\)-adic integers that are algebraically independent over~\(\QQ\). We consider the groups
\[
  H_*=\ZZ_p\cap(\QQ+\QQ\rho_*),\qquad H_i=\ZZ_p\cap(\QQ+\QQ\rho_*+\QQ\rho_i),\qquad H=\ZZ_p\cap\bigl(\QQ+\QQ\rho_*+\textstyle\sum_i\QQ\rho_i\bigr),
\]
for \(0\le i\le4\). Every homomorphism from \(H_*\) or \(H_i\) to \(H\) is the multiplication with an element of~\(\Lambda\). Indeed, these groups are
dense in \(\ZZ_p\) and have the \(p\)-adic topology as the topology induced by~\(\ZZ_p\), so the homomorphism is the multiplication with some
\(c\in\ZZ_p\). We have \(c\in H\) and \(c\rho_*\in H\), and since the products \(\rho_*^2\) and \(\rho_i\rho_*\) are linearly independent of
\(1,\rho_*,\rho_0,\dots,\rho_4\), this implies \(c\in\QQ\).

Let \(F\) be a free abelian group of rank~\(\mu\). Corner shows that \(F\) has direct summands \(U,U_0,\dots,U_4\), where \(U\) has the rank \(\mu\)
and \(U_0+U\) is a direct sum and a direct summand of \(F\), with the following property. If \(N\) and \(N'\) are \(\Lambda\)-modules and
\(\varphi\colon F\otimes N\to F\otimes N'\) is a \(\Lambda\)-linear map with \(\varphi(U_i\otimes N)\subset U_i\otimes N'\) for \(1\le i\le4\) and
\(\varphi(U_0\otimes N)\subset(U_0+U)\otimes N'\), then \(\varphi=\id_F\otimes\psi\) for a \(\Lambda\)-linear map \(\psi\colon N\to N'\)
\cite[Lemma~\(\alpha\), p.~57, and Proposition~\(\beta\), p.~59]{Corner1989}. We choose a basis of \(U\) and different elements \(v_j,v_j'\) of this
basis for all \(j\in J\). For a torsion-free \(J\)-module \(N\) let \(U_i(N)=U_i\otimes N\) for \(1\le i\le4\), and let
\[
  U_0(N)=U_0\otimes N+\sum_{j\in J}\{v_j\otimes x+v_j'\otimes jx\mid x\in N\}.
\]
These are direct summands of \(F\otimes N\). We define
\[
  \bA(N)=F\otimes N\otimes H_*+\sum_{i=0}^4U_i(N)\otimes H_i\ \subset\ F\otimes N\otimes H,
\]
where the tensor products with \(H_*\), \(H_i\) and \(H\) are formed over~\(\Lambda\). Clearly \(\bA\) is an additive functor, and \(|\bA(M)|=\mu\).

Let \(\theta\colon\bA(N)\to\bA(M)\) be a homomorphism. The group \(F\otimes M\otimes H\) is a direct sum of copies of~\(H\). For \(x\in F\otimes N\) the
components of the homomorphism \(H_*\to F\otimes M\otimes H\), \(h\mapsto\theta(x\otimes h)\), are therefore multiplications with elements
of~\(\Lambda\), and only finitely many of them are not~\(0\), as one sees for \(h=1\). So \(\theta(x\otimes h)=\varphi(x)\otimes h\) for a homomorphism
\(\varphi\colon F\otimes N\to F\otimes M\). It is \(\Lambda\)-linear, because \(F\otimes M\) is torsion-free. For \(x\in U_i(N)\) the same argument with \(H_i\) in place of \(H_*\) shows that
\(\theta(x\otimes h)=\varphi(x)\otimes h\) for all \(h\in H_i\). In particular \(\varphi(x)\otimes\rho_i\) belongs to~\(\bA(M)\). If we compare the
coefficients of \(\rho_i\) in \(\QQ\otimes\bA(M)\), we see that \(\varphi(x)\in\QQ\otimes U_i(M)\), and so \(\varphi(x)\in U_i(M)\), because \(U_i(M)\)
is a direct summand of~\(F\otimes M\). Hence \(\varphi(U_i(N))\subset U_i(M)\) for \(0\le i\le4\), and Corner's result gives
\(\varphi=\id_F\otimes\psi\) with a homomorphism \(\psi\colon N\to M\). For \(x\in N\) and \(j\in J\) the element
\(v_j\otimes\psi(x)+v_j'\otimes\psi(jx)\) belongs to \(U_0(M)\), so \(\psi(jx)=j\psi(x)\). This shows that \(\theta=\bA(\psi)\) with
\(\psi\in\Hom_J(N,M)\), and \(\psi\) is determined by~\(\theta\).
\end{proof}

We put \(A_\mu=\bA(M)\) if \(\mu\) is uncountable, and \(A_{\aleph_0}=\ZZ\).

\subsection{The end of the proof of Theorem \ref{thm:D}}

\begin{proof}[Proof of \ref{D:c}\(\Rightarrow\)\ref{D:a}]
Let \(\kappa\) be an ordinal of uncountable cofinality for which there is no ultrafilter as in~\ref{D:a}. We describe the case of an
uncountable~\(\mu\). In the case \(\mu=\aleph_0\) one replaces \(\Lambda\) and \(M\) by \(\ZZ\), \(J\) by the empty set, the functor \(\bA\) by the
identity and Lemma~\ref{lem:J} by Corollary~\ref{cor:Z}.

For \(\alpha<\kappa\) let \(S_\alpha=[\alpha,\kappa)\), and let \(S_\alpha^{(2)}\) be the set of the pairs \(\xi<\eta\) in~\(S_\alpha\). We have an exact
sequence of \(J\)-modules
\[
  0\longrightarrow M\longrightarrow M^{S_\alpha}\xrightarrow{\ \delta\ }M^{S_\alpha^{(2)}}\longrightarrow C_\alpha\longrightarrow0,\qquad
  (\delta g)(\xi,\eta)=g(\eta)-g(\xi),
\]
where \(M\) is embedded as the module of the constant functions. It splits: the map \(g\mapsto g(\alpha)\) splits the first inclusion, and the image of
\(\delta\), which is isomorphic to \(\{g\mid g(\alpha)=0\}\), is a direct factor, because one recovers such a \(g\) from \(\delta g\) by
\(g(\xi)=(\delta g)(\alpha,\xi)\). So \(C_\alpha\) is torsion-free, and the sequence remains exact if one applies \(\bA\) and then \(\Hom(-,A_\mu)\). Let
\(G_\alpha=\bA(C_\alpha)\). With the restriction of functions the \(G_\alpha\) form a chain of abelian groups. By Lemmas \ref{lem:corner}
and~\ref{lem:J} we obtain an exact sequence of inverse systems
\begin{equation}\label{eq:Q}
  0\longrightarrow\Hom(G_\alpha,A_\mu)\longrightarrow\Lambda^{(\mathcal B_1(\alpha))}\longrightarrow\Lambda^{(\mathcal B_0(\alpha))}\longrightarrow\Lambda
  \longrightarrow0.
\end{equation}
Here \(\mathcal B_0(\alpha)\) is the set of the \(\mu^+\)-complete ultrafilters on \(\kappa\) that contain \(S_\alpha\), and \(\mathcal B_1(\alpha)\) is the set of the
\(\mu^+\)-complete ultrafilters on \(\kappa^{(2)}=S_0^{(2)}\) that contain~\(S_\alpha^{(2)}\). We write \(\Lambda^{(\mathcal B)}\) for the free module with the
basis~\(\mathcal B\). The sets \(\mathcal B_0(\alpha)\) and \(\mathcal B_1(\alpha)\) decrease when \(\alpha\) increases, the transition maps of \eqref{eq:Q} are the inclusions, and
\(\Lambda\) is the constant system.

(1) We have \(\varprojlim\Lambda^{(\mathcal B_0(\alpha))}=0\). For this group is the intersection of the \(\Lambda^{(\mathcal B_0(\alpha))}\), hence the free module with the
basis \(\bigcap_\alpha \mathcal B_0(\alpha)\), and this set is empty by assumption.

(2) We have \(\varprojlim^1\Lambda^{(\mathcal B_1(\alpha))}=0\). Let \(\mathcal B=\mathcal B_1(0)\). As \(\varprojlim^1\) of the constant system \(\Lambda^{(\mathcal B)}\) is \(0\), it suffices to
show that \(\Lambda^{(\mathcal B)}\to\varprojlim\Lambda^{(\mathcal B\setminus \mathcal B_1(\alpha))}\) is surjective. An element of the right hand side is a function on the union of the
increasing sets \(\mathcal B\setminus \mathcal B_1(\alpha)\) whose restriction to each of them has finite support. Since \(\kappa\) has uncountable cofinality, every
countable subset of the union is contained in one of these sets. So the function has finite support, and it comes from~\(\Lambda^{(\mathcal B)}\).

Let \(R_\alpha\) be the kernel of \(\Lambda^{(\mathcal B_0(\alpha))}\to\Lambda\). By (1) the connecting homomorphism \(\Lambda\to\varprojlim^1R_\alpha\) is
injective, and by (2) the connecting homomorphism \(\varprojlim^1R_\alpha\to\varprojlim^2\Hom(G_\alpha,A_\mu)\) is injective. So
\(\varprojlim^2\Hom(G_\alpha,A_\mu)\ne0\), and by Lemma~\ref{lem:lim2} the map \(\Ext(G_\kappa,A_\mu)\to\varprojlim\Ext(G_\alpha,A_\mu)\) with
\(G_\kappa=\varinjlim G_\alpha\) is not surjective. As in the proof of Theorem~\ref{thm:EM} this is the map in \ref{D:c} for the chain of the simply
connected spaces \(X_\alpha=K(G_\alpha,2)\), and the corresponding map for the chain of the spectra~\(HG_\alpha\).
\end{proof}

\subsection{Large cardinals}

Let \(\delta\le\lambda\) be uncountable cardinals. The cardinal \(\lambda\) is called \emph{\(\delta\)-strongly compact} if every \(\lambda\)-complete
filter on any set is contained in a \(\delta\)-complete ultrafilter. This notion is due to Bagaria and Magidor; see~\cite{Usuba2021}. For regular
\(\lambda\) it is the \(L_{\delta\omega}\)-compactness of infinitary logic. This has been characterized by homomorphisms of abelian groups and modules,
for \(\delta=\omega_1\) by Eda and Abe \cite[Theorem~1]{EdaAbe1987} and for all successor cardinals \(\delta\) by Eda \cite[Theorem~3.1]{Eda1990}.
Part~\ref{card:compact} of the following corollary is another characterization of this kind.

\begin{corollary}\label{cor:cardinals}
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{card:small} Let \(\kappa\) be an ordinal of uncountable cofinality that is smaller than the first measurable cardinal, if there is one. Then
there is a chain of simply connected spaces \((X_\alpha)_{\alpha<\kappa}\) for which \(H^3(X_\kappa;\ZZ)\to\varprojlim H^3(X_\alpha;\ZZ)\) is not
surjective.
\item\label{card:measurable} Let \(\kappa\) be a measurable cardinal. If \((X_\alpha)_{\alpha<\kappa}\) is a chain of pointed connected spaces and \(Y\) a
pointed connected space with \(|\pi_n(Y)|<\kappa\) for all \(n\), then \([X_\kappa,Y]\to\varprojlim[X_\alpha,Y]\) is surjective.
\item\label{card:compact} Let \(\mu<\lambda\) be infinite cardinals. The cardinal \(\lambda\) is \(\mu^+\)-strongly compact if and only if for every regular
cardinal \(\kappa\ge\lambda\) and every chain \((X_\alpha)_{\alpha<\kappa}\) of simply connected spaces the map
\(H^3(X_\kappa;A_\mu)\to\varprojlim H^3(X_\alpha;A_\mu)\) is surjective.
\end{enumerate}
\end{corollary}

\begin{proof}
An ultrafilter as in Theorem~\ref{thm:D}\ref{D:a} contains no set with only one element. On a set that is smaller than the first measurable
cardinal there is no such \(\omega_1\)-complete ultrafilter. This proves~\ref{card:small}. A measurable cardinal \(\kappa\) has a \(\kappa\)-complete
ultrafilter that contains no set with only one element, and hence no set with fewer than \(\kappa\) elements. The supremum of the cardinals
\(|\pi_n(Y)|\) and \(\aleph_0\) is a cardinal \(\mu<\kappa\), because \(\kappa\) is regular and uncountable. So \ref{card:measurable} follows from
Theorem~\ref{thm:D}. If \(\kappa\) is regular, then an ultrafilter contains all \([\alpha,\kappa)\) if and only if all its elements have the
cardinality~\(\kappa\). By a theorem of Usuba \cite[Theorem~1.2]{Usuba2021} the cardinal \(\lambda\) is \(\delta\)-strongly compact if and only if there is
such a \(\delta\)-complete ultrafilter on every regular cardinal \(\kappa\ge\lambda\). This proves~\ref{card:compact}.
\end{proof}

If \(\mu\ge|\kappa|\), then a \(\mu^+\)-complete ultrafilter on \(\kappa\) contains a set with one element, so \ref{D:a} is false. This gives the
consequence of Theorem~\ref{thm:D} for \(\mu=|\kappa|\) that was mentioned in the introduction.

\end{document}